\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.86in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174C6D}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\mathsf T}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\one}{\mathbf 1}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Equality and finite wire costs on three sites},
  pdfauthor={Xi-jia SHEN},pdfsubject={Supplementary results on finite shared indices}}
\title[Equality and finite wire costs]{Equality and finite wire costs on three sites}
\author{Xi-jia SHEN}
\date{December 2026}
\begin{document}
\begin{abstract}
We study the cost of producing a diagonal tensor at three Euclidean
sites from pairwise shared indices. For $N=mK$ labels and at most
$m$ summands, equality at the path cost forces the outputs to be the
blocks of an ordered partition into sets of size $K$. This remains
true in an explicit neighborhood of collinearity. For a single exact
restriction with four labels the minimum is twice the sum of the
two shortest edge lengths. A separate three-label calculation gives
the exact effect of a half-unit error budget in a specified model.
\end{abstract}
\maketitle

\section{The model and the equality question}\label{sec:setting}
Can cancellation hide non-diagonal terms in an optimal decomposition
of a diagonal tensor? We answer this for nearly collinear sites.

The companion note \cite{FW} studies the single-term exact cost near collinearity and at four sites. Bryant and Tupper \cite[\S6]{BT} reformulate the Euclidean spectral price in terms of mean-width diversity. Our focus here is the finite cost and rigidity of exact sums and specified single-term models.

We use the model of \cite[\S1.1]{ATG}. Fix three distinct sites
$A,B,C$ in the plane. Write $[N]=\{1,\ldots,N\}$ and use logarithms
to base two. A wire is a pair of sites carrying $\sum_{i=1}^w e_i\otimes e_i$
for a positive integer width $w$. Parallel wires merge by identifying
their joint index at both endpoints. With widths $x,y,z$ on
$AC,BC,AB$, respectively, a product of wires is
\begin{equation}\label{eq:input}
 W(x,y,z)=\sum_{\alpha\in[x],\,\beta\in[y],\,s\in[z]}
   e_{\alpha s}\otimes e_{\beta s}\otimes e_{\alpha\beta}.
\end{equation}
A width of one represents an absent edge. An output term $Z_i$ is
the image of such a product under a tensor product of three complex
linear maps, one per site, each with codomain $\C^N$. The maps may
mix all coordinates at their own site. Each term has its own widths
and maps, and its cost is
\[
 c_i=|AC|\log x_i+|BC|\log y_i+|AB|\log z_i.
\]
For an integer $m\ge1$ the exact problem minimizes $\max_i c_i$
over
\begin{equation}\label{eq:decomposition}
 D_N=\sum_{j=1}^N e_j^{\otimes3}=\sum_{i=1}^s Z_i,\qquad 1\le s\le m .
\end{equation}
The summands have a common output space. A path of width $N$ on
two edges gives a feasible term by matching the two labels at the
common site. All lengths are positive, so any fixed upper bound on
cost leaves finitely many width lists. The minimum is attained.

\subsection{The rigidity statement}
Take $A=(0,0)$, $B=(1,0)$, $C=(a,h)$ with $0<a<1$. Put
\[
 l=|AC|,\quad r=|BC|,\quad
 \delta=(l+r-1)/2,\quad \mu=\min(a,1-a).
\]

\begin{theorem}[Ordered blocks]\label{thm:blocks}
Let $m,K\ge1$ be integers, $N=mK$, and
$0\le\delta\le\mu/(20K)$. The minimum in \eqref{eq:decomposition}
is $(l+r)\log K$. If every $c_i\le(l+r)\log K$, then $s=m$,
all triples of widths are $(K,K,1)$, and there is a unique ordered
partition $[N]=I_1\sqcup\cdots\sqcup I_m$ with
\begin{equation}\label{eq:blocks}
 |I_i|=K,\qquad Z_i=\sum_{j\in I_i}e_j^{\otimes3}\quad (1\le i\le m).
\end{equation}
Conversely every such partition is realized at the minimum.
Uniqueness is for the given ordered outputs.
\end{theorem}

\section{Recovering the blocks}\label{sec:slices}
The cost bound must control the dimensions at both endpoints.
On the line, the all-ones slice will force both dimensions to equal
$K$. Recovering the block itself uses all coordinate slices.
Off the line we will also have to bound the wire that bypasses $C$.

Contract $Z_i$ at $C$ with a covector $t=(t_j)_{j=1}^N$ and view
the result as an $N$ by $N$ matrix $Z_i(t)$ with row index at $A$.
The maps at $A,B$ have matrices $A_i,B_i$ with $x_i z_i,y_i z_i$
columns, respectively. From \eqref{eq:input},
\begin{equation}\label{eq:slices}
 Z_i(t)=A_i\big(M_i(t)\otimes I_{z_i}\big) B_i^{\tr},
 \qquad \sum_i Z_i(t)=\diag(t).
\end{equation}
The entries of the $x_i$ by $y_i$ matrix $M_i(t)$ pair $t$ with the
columns of the map at $C$. Transposition here is bilinear, with no
complex conjugation.

\begin{lemma}\label{lem:blocks}
Suppose \eqref{eq:decomposition} holds with $s=m$, $N=mK$, and
$x_i z_i=y_i z_i=K$ for every $i$. Then \eqref{eq:blocks} holds
for a unique ordered partition, and $z_i=1$ for every $i$.
\end{lemma}

\begin{proof}
Let $U_i=\im A_i$ and $V_i=\im B_i$. Since the sum in
\eqref{eq:slices} at $t=\one$ is the identity, its columns span
$\C^N$ and belong to $\sum_i U_i$. Its transposed rows likewise
belong to $\sum_i V_i$ and span $\C^N$. Each space has dimension at
most $K$ and $N=mK$, so both sums are direct and every space has
dimension $K$. In particular $A_i,B_i$ are injective.

Let $P_i,Q_i$ be the algebraic projections onto $U_i,V_i$ along
the other summands of their respective decompositions. Applying
these projections to \eqref{eq:slices} gives
\begin{equation}\label{eq:projection}
 P_i\diag(t)=Z_i(t)=\diag(t)Q_i^{\tr}.
\end{equation}
At $t=\one$ we obtain $P_i=Q_i^{\tr}$. Hence $P_i$ commutes with
every diagonal matrix, in particular each coordinate projection.
It is diagonal and idempotent, with $K$ entries equal to one and
all other entries zero. Since $\sum_i P_i=I_N$, the supports form
an ordered partition. Equation~\eqref{eq:projection} on the
coordinate covectors gives exactly \eqref{eq:blocks}, and
$P_i=Z_i(\one)$ determines the support uniquely.

For a label in $I_i$, its coordinate slice in $Z_i$ has rank one.
Multiplication on the left by the injection $A_i$ and on the right
by the surjection $B_i^{\tr}$ preserves the rank of the middle
matrix in \eqref{eq:slices}. A nonzero entry of $M_i(t)$ contributes
a nonsingular $z_i$ by $z_i$ submatrix of $M_i(t)\otimes I_{z_i}$.
Thus $z_i=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:blocks} on the line]
Put $p_i=x_i z_i$, $q_i=y_i z_i$ and
$r_i=\rk Z_i(\one)$. For $h=0$ we have
$2^{c_i}=p_i^a q_i^{1-a}$, so
\[
 mK=N\le\sum_i r_i\le\sum_i\min(p_i,q_i)
 \le\sum_i p_i^a q_i^{1-a}\le sK\le mK.
\]
Equality throughout forces $s=m$. Each term in each difference is
nonnegative, and the weights $a,1-a$ are positive. Hence
$p_i=q_i=K$ for every $i$. Lemma~\ref{lem:blocks} gives the assertion
about the outputs and forces $x_i=y_i=K$.

For the converse, choose a bijection $[K]\to I_i$ in each term.
Use it at both endpoints to relabel the $K$ incoming basis vectors.
At $C$ discard unequal pairs and send equal pairs to the same
relabeling. This realizes \eqref{eq:blocks} at cost $(l+r)\log K$
for every $h$. The forced widths rule out a smaller maximum cost.
\end{proof}

\newpage
\section{The same equality off the line}\label{sec:capacity}
For a triple of positive widths define the integer
\begin{equation}\label{eq:g}
 g(x,y,z)=\min_{0\le j\le\min(x,z),\ j\in\Z}
      \big\{(x-j)(z-j)+jy\big\}.
\end{equation}
The expression comes from stratifying $XY=0$ by the rank of $X$,
as in the geometric rank calculation of Kopparty, Moshkovitz and
Zuiddam \cite[Theorem~17]{KMZ}. We include the needed
inequality for sums with a common output, over $\C$.

\begin{lemma}\label{lem:capacity}
Every exact decomposition \eqref{eq:decomposition} satisfies
$N\le\sum_i g(x_i,y_i,z_i)$.
\end{lemma}

\begin{proof}
For a homogeneous quotient $R$ of a polynomial ring in finitely many
variables, let $H_R(t)=\sum_{k\ge0}\dim_{\C}(R_k)t^k$ for $0<t<1$.
The polynomial ring bounds this series from above. Imposing a
homogeneous linear relation $f=0$ gives
\begin{equation}\label{eq:linear}
 H_{R/(f)}(t)\ge(1-t)H_R(t),
\end{equation}
since the dimension lost in degree $k$ is at most $\dim R_{k-1}$,
the dimension of the domain of multiplication by $f$ in that degree.
Take $R_{-1}=0$.

For each term introduce disjoint arrays of variables $X_i,Y_i$
of sizes $x_i$ by $z_i$ and $z_i$ by $y_i$. Let $R$ be the quotient
by the entries of all $X_iY_i$ and write
$P=\sum_i z_i(x_i+y_i)$, $G_*=\sum_i g(x_i,y_i,z_i)$.
We claim $H_R(t)\ge(1-t)^{-(P-G_*)}$. For one term omit subscripts.
Choose a minimizing $j$ in \eqref{eq:g}. For $j>0$, take
\[
 X=\begin{pmatrix}U&V\\ W'&W'U^{-1}V\end{pmatrix},\qquad
 Y=\begin{pmatrix}-U^{-1}VB'\\ B'\end{pmatrix}
\]
with $U$ an invertible $j$ by $j$ matrix, $V$ of size $j$ by $z-j$,
$W'$ of size $x-j$ by $j$ and $B'$ of size $z-j$ by $y$.
Then $XY=0$. The free entries of $U,V,W',B'$ are actual coordinates
of $X,Y$ and vary over a nonempty open set of dimension
\[
  j(x+z-j)+(z-j)y=z(x+y)-g(x,y,z).
\]
Empty blocks are allowed. If $j=0$, use $X=0$ and arbitrary $Y$.
A polynomial in the free entries that vanishes on the indicated open
set is zero. This holds simultaneously for all terms by taking
the product of the open sets. Thus all monomials in those $P-G_*$
coordinates are linearly independent in $R$, proving the claim.

Now adjoin $2N$ variables $u,v$ for the two output covectors at
$A,B$. This multiplies the series by $(1-t)^{-2N}$. Impose the
$P$ linear relations setting $X_i,Y_i$ to the arrays obtained by
pulling these covectors back through $A_i,B_i$, with the second
array indexed by $(s,\beta)$. By \eqref{eq:input}, each coordinate
of the total contraction at $C$ is a linear combination of the
resulting product entries. Eliminating $X_i,Y_i$ gives the quotient
in $u,v$ by all those entries. Replacing their ideal by the smaller
ideal generated by the output coordinates can only increase the
series. By \eqref{eq:decomposition} the latter coordinates are
exactly $u_jv_j$, $j\in[N]$. Repeated use of \eqref{eq:linear} gives
\[
 (1-t)^{-(2N-G_*)}
 \le H_{\C[u,v]/(u_1v_1,\ldots,u_Nv_N)}(t)
 =\left(\frac{1+t}{1-t}\right)^N .
\]
Indeed, for each pair $u_j,v_j$ the allowed monomials are the
constant and the positive powers of either variable. Multiplying
by $(1-t)^N$ gives $(1-t)^{G_*-N}\le(1+t)^N$. Letting $t$ increase
to one rules out $G_*<N$.
\end{proof}

\begin{lemma}\label{lem:bridge}
For $K\in\Z_{\ge1}$ with $g(x,y,z)\ge K$ we have $xz,yz,xy\ge K$.
Writing
$u=\log(xz/K)$, $v=\log(yz/K)$, we have
\begin{equation}\label{eq:z}
 \log z\le6K(u+v).
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{eq:g}, $j=0$ and $j=\min(x,z)$ give the three product
inequalities. Hence $u,v\ge0$ and $u+v\ge\log(z^2/K)$. If $z=1$
we are done. Assume $z\ge2$ and put $\rho=z^2/K$.
When $z\le2x$, the choice $j=\floor{z/2}$ gives
\[
 K\le x(z-j)+jy-j(z-j)
 \le\max(xz,yz)-\floor{z^2/4}.
\]
Here the first two terms form a convex combination of $xz,yz$,
and $\floor{z^2/4}\ge z^2/5$ by separating even and odd $z$.
When $z>2x$, we have $yz>2xy\ge2K$. In both cases
\[
 u+v\ge\log(1+\min(\rho/5,1))\ge\min(\rho,1)/10,
\]
using $\log(1+t)\ge t$ on $[0,1]$ by concavity.
If $\rho\le1$, then $6K(u+v)\ge3z^2/5\ge\log z$ because
$\log z\le z\le z^2/2$. If $\rho\ge1$, then $u+v\ge1/10$,
so $2\log z\le\log K+u+v\le11K(u+v)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:blocks}]
Suppose $0<\delta\le\mu/(20K)$. Consider any term with
$g(x,y,z)\ge K$. Its cost satisfies, by Lemma~\ref{lem:bridge},
\[
 c-(l+r)\log K
 =lu+rv-2\delta\log z
 \ge(\mu-12K\delta)(u+v).
\]
The coefficient is positive, including at the upper endpoint.
The budget forces $u=v=0$, then $z=1$ by \eqref{eq:z}, and
$x=y=K$. In particular $g(K,K,1)=K$. Thus every summand has
$g\le K$, and any summand attaining $K$ has these widths.
Lemma~\ref{lem:capacity} gives
$N\le\sum_i g(x_i,y_i,z_i)\le sK\le mK=N$, so all terms attain
$K$ and $s=m$. Lemma~\ref{lem:blocks} and the path construction
finish the proof.
\end{proof}

\section{A full endpoint and four output labels}\label{sec:fourlabels}

The condition in Lemma~\ref{lem:capacity} is necessary. To see why
it can fail to be sufficient for a single term, consider an endpoint
whose input dimension already equals the output dimension.

\begin{lemma}\label{lem:end}
Let $x,y,z,N$ be positive integers and $yz=N$. A single restriction
of $W(x,y,z)$ to $D_N$ exists if and only if $x\ge N$.
\end{lemma}

\begin{proof}
Regard the $B$ coordinate as a row index and the other two
coordinates jointly as a column index. This flattening of $D_N$
has rank $N$. The map at $B$ is square of size $N$ and must
therefore be invertible. Write the coefficients for output
$i$ at $A$ as a $z$ by $x$ matrix $P_i$ indexed by $(s,\alpha)$,
and those for output $j$ at $C$ as an $x$ by $y$ matrix $Q_j$ indexed
by $(\alpha,\beta)$. Before applying the map at $B$, the vector at
$B$ for these two outputs is $P_iQ_j$ arranged as a vector. Therefore
\[
 P_iQ_j=0\quad(i\ne j),\qquad P_iQ_i\ne0 .
\]
Choose $v_i\in\im Q_i$ with $P_iv_i\ne0$. Applying $P_j$ to a
linear relation among the $v_i$ shows that its $j$th coefficient
vanishes, so $\C^x$ contains $N$ independent vectors.

Conversely, identify $[N]$ with $[z]\times[y]$. Encode the pair
$(s,\beta)$ by one of the first $N$ labels of the $AC$ wire. At $B$
output the pair observed there. At $A$ compare the first component
of the encoded pair with the $AB$ label and at $C$ compare the
second component with the $BC$ label. Each site outputs the encoded
pair on agreement and zero otherwise. Send unused $AC$ labels to
zero. Exactly one input triple survives for each pair, with the same
output at all three sites.
\end{proof}

In particular $g(3,2,2)=\min\{6,4,4\}=4$, yet the widths $(3,2,2)$
cannot produce $D_4$ by one restriction.

\begin{theorem}[Four labels on three sites]\label{thm:four}
For any three distinct sites, order the edge lengths
$d_1\le d_2\le d_3$ and denote the corresponding widths by
$w_1,w_2,w_3$. The minimum cost for one exact restriction to $D_4$
is $2(d_1+d_2)$. If $d_2<d_3$, the unique minimizing widths in this
order are $(4,4,1)$. If $d_2=d_3$, both $(4,4,1)$ and $(4,2,2)$
attain the minimum.
\end{theorem}

\begin{proof}
The first two edges with width four give the path upper bound. For
any feasible input, every pair of widths has product at least four
by the rank of the corresponding one-site flattening. If some pair
has product four, apply Lemma~\ref{lem:end} at its common site to
see that the remaining width is at least four. If all pair products
exceed four, a smallest width of one forces both others to be at
least five. A smallest width of two forces both others to be at least
three. The remaining case has all widths at least three. Thus in
every case $w_1w_2w_3\ge16$. In the original length order,
\begin{align*}
 c &= d_1\log(w_1w_2w_3)+(d_2-d_1)\log(w_2w_3)+(d_3-d_2)\log w_3\\
   &\ge 4d_1+2(d_2-d_1)=2(d_1+d_2).
\end{align*}
If $d_2<d_3$, equality forces $w_3=1$, hence $w_1,w_2\ge4$.
Positivity of $d_1,d_2$ then gives $w_1=w_2=4$. If $d_2=d_3$,
use the converse of Lemma~\ref{lem:end} at the common site of the
last two edges to realize $(4,2,2)$ with cost $2d_1+d_2+d_3$.
\end{proof}

For example, take $a=h/10$ with $0<h\le20/101$. Then
$l^2=101h^2/100$ and $r^2=1-h/5+101h^2/100$. For $0<h<20/101$
both lengths are less than one, so the unique minimizing widths on
$AC,BC,AB$ are $(4,4,1)$. At $h=20/101$ one has $r=1$ and
$l<1$, giving the tie. The value $h=0$ on this path would identify
two sites and is excluded.

\section{A half-unit error at the midpoint}\label{sec:half}

For the following fixed placement we allow two errors. Take $a=1/2$, $h=0$,
$N=3$ and one term. In the notation of \cite[\S1.2]{ATG}, take
$b=q=1$. Require a decomposition
\begin{equation}\label{eq:half}
 D_3=Z+G+L,\qquad Z\in(\tfrac12\Z)^{3\times3\times3},\qquad
 G\in(2\Z)^{3\times3\times3},\qquad \|L\|_F\le\tfrac12 ,
\end{equation}
where $Z$ is the output of a wire product under the same complex
linear maps as before. The size of $G$ is unrestricted. The norm is
the square root of the sum of the squared absolute entries. The
absolute budget $1/2$ is the relative budget $1/(2\sqrt3)$.
The entry condition applies to $Z$ itself and places no separate
condition on the local matrices.

\begin{theorem}\label{thm:half}
The minimum cost under \eqref{eq:half} is
$\tfrac12\log 6<\log 3$. The exact cost with $G=L=0$ is $\log 3$.
\end{theorem}

\begin{proof}
The exact value follows from Theorem~\ref{thm:blocks} with $m=1$
and $K=3$. Write $e_{ijk}=e_i\otimes e_j\otimes e_k$. For the upper
bound under \eqref{eq:half}, take
\begin{align*}
 Z&=(e_1-2e_2)\otimes
       (e_1\otimes e_1-\tfrac12 e_2\otimes e_2)+e_{333},\\
 G&=2e_{211},\qquad L=\tfrac12 e_{122}.
\end{align*}
Expanding verifies $Z+G+L=D_3$ and the norm budget is attained.
Use $(x,y,z)=(2,3,1)$. At $A$ send the two basis vectors to
$e_1-2e_2$ and $e_3$. At $B$ keep the basis. At $C$ send the
basis vectors for $(1,1),(1,2),(2,3)$ to $e_1,-e_2/2,e_3$,
respectively, and all others to zero.

For the lower bound, \eqref{eq:half} makes $L$ half-integral. The norm bound
allows at most one nonzero entry, of value $\pm1/2$. In the
flattenings at $A$ and $B$ respectively, select the three columns
on which the other two indices agree. These square matrices are
\[
 U_{ij}=Z_{ijj},\qquad V_{ij}=Z_{jij}\qquad(i,j\in[3]).
\]
In each matrix the contribution from $D_3-G$ has odd diagonal and
even off-diagonal entries. Its determinant is odd, since only the
identity permutation contributes an odd product. If the exceptional
entry of $L$ occurs in this matrix, delete its row and the column
of the same index. The resulting principal minor of order two
still has odd determinant. Both flattening ranks are therefore
at least two.

An exceptional tensor entry at $(i,j,k)$ can affect both matrices
only if $j=k$ and $i=k$. In this case it is diagonal in each matrix.
Doubling the affected row in each gives an integer matrix with
odd diagonal and even off-diagonal entries, hence full rank.
In every other case at least one of the two matrices is unaffected
and has full rank. Thus the product of the two flattening ranks
is at least six. The input dimensions imply $(xz)(yz)\ge6$, so
\[
 c=\tfrac12\log\big((xz)(yz)\big)\ge\tfrac12\log6.
\]
The indicated widths attain this value, and $6<9$ makes the saving
strict.
\end{proof}

\section*{Scope and verification}
The ordered partition theorem concerns exact sums with a maximum
cost constraint. The last two sections concern one restriction each.
Only Section~\ref{sec:half} permits errors, at its stated parameters.
In particular the two rank tests there share one error tensor.
We use no general comparison theorem for simultaneous errors.

The accompanying proof-status table gives the corresponding Lean
statements and the conversion between natural and binary logarithms.
The recorded semantic checks are provisional and come from one AI
model family. Independent peer review remains outstanding. No
exhaustive priority search has been made.

\medskip
\noindent\textit{Contribution and AI disclosure.}
Xi-jia SHEN initiated and organized this human-directed AI research and is the submitting contributor. AI systems carried out the main mathematical derivations, Lean formalization, checking and drafting. The text is primarily AI-generated; no part of the proof has been checked and understood by a human at the time of submission. The Lean kernel checks the stated formal propositions; the correspondence between these and the prose is provisional. The \href{https://github.com/shenxijia6-lang/atg-finite-scale-notes/tree/0904e64a4579ede64afc482d8610aa27dce7ae8e}{public repository} provides the pinned formalization and proof-status table.


\begin{thebibliography}{KMZ}
\bibitem[BT]{BT}
D.~Bryant and P.~Tupper, \emph{Euclidean Tensor Geometry and Diversity Theory}, preprint, December 2026.
\href{https://arxiv.org/abs/2612.34058v1}{arXiv:2612.34058v1}.

\bibitem[FW]{FW}
Xi-jia SHEN (contributor), \emph{Finite wire costs for a shared index near collinearity}, Hexagon preprint, December 2026.
\href{https://hexagonmath.org/2612.06938v1}{hexagon:2612.06938v1}.

\bibitem[KMZ]{KMZ}
S.~Kopparty, G.~Moshkovitz and J.~Zuiddam,
\emph{Geometric rank of tensors and subrank of matrix multiplication},
35th Computational Complexity Conference (CCC 2020), LIPIcs
\textbf{169} (2020), 35:1--35:21.
\href{https://doi.org/10.4230/LIPIcs.CCC.2020.35}{doi:10.4230/LIPIcs.CCC.2020.35}.

\bibitem[ATG]{ATG}
OpenAI, \href{https://github.com/openai/math/blob/2c4c41bc28c6b9ea621a8ca587988cfff55c269c/preprints/Arithmetic-tensor-geometry-December-11-2026/build/main.tex}{\emph{Arithmetic tensor geometry}}, preprint, December 2026.
\end{thebibliography}
\end{document}